\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{lmodern,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{23,57,79}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfdisplaydoctitle=true]{hyperref}
\usepackage{longtable,booktabs,array,calc,graphicx}
\usepackage[T1]{fontenc}
\usepackage{fancyvrb}

\newsavebox{\formula}
\newcommand{\fitmath}[1]{\sbox{\formula}{$\displaystyle #1$}\ifdim\wd\formula>\linewidth\resizebox{\linewidth}{!}{\usebox{\formula}}\else\usebox{\formula}\fi}
\newcommand{\paperTitle}{Word invariants for the complex group of type \(G_2\)}
\newcommand{\shortTitle}{Word invariants}
\newcommand{\plainTitle}{Word invariants for the complex group of type G2}
\newcommand{\paperVersion}{2}

\colorlet{green}{ink}\colorlet{lake}{ink}\colorlet{navy}{ink}

\pdftrailerid{}
\hypersetup{pdftitle={\plainTitle},pdfauthor={},
  pdfsubject={Mathematics preprint, version \paperVersion}}

\begin{document}
\thispagestyle{plain}
{\small\scshape\color{ink} Research preprint\enspace\textbar\enspace v\paperVersion\par}
\vspace{2mm}
{\LARGE\bfseries\raggedright\color{ink} \paperTitle\par}
\vspace{1mm}
\hrule
\vspace{4mm}

\textbf{Abstract.} For simultaneous conjugation on two or more copies of the complex group of type \(G_2\), class functions evaluated on words do not generate the invariant ring. We construct an invariant whose mixed quadratic coefficients on a four-dimensional slice violate a symmetry forced by every word. This answers Jun Yu's Question 4.1 and Lawton and Sikora's Question 11 negatively.

\href{https://arxiv.org/pdf/1806.06316v6\#page=18}{Yu, Question 4.1} asks about generation by one-argument invariants. In Proposition 4.1 Yu exhibits a cubic obstruction for \(\mathrm{SO}_4\). We use a mixed coefficient of such a cubic after fixing the first argument. The crucial point is that the first argument also recovers the involution defining the subgroup.

For a connected complex reductive group \(G\), let \(R_n(G)=\mathbf C[G^n]^G\) for simultaneous conjugation. Let \(W_n(G)\) be generated by \(f(w)\) for regular class functions \(f\) on \(G\) and positive words \(w\) in the \(n\) entries, as in \href{https://arxiv.org/abs/1806.06316v6}{Yu, §4}. Allowing inverses makes no difference. Indeed for a character in any representation, Cayley--Hamilton expresses the inverse of an entry as a polynomial in it with regular class-function coefficients, including the inverse determinant. Characters span the regular class functions.

\textbf{Theorem.} For \(G=G_2(\mathbb C)\) and every \(n\ge 2\) we have \(W_n(G)\ne R_n(G)\). A failure for two entries suffices by specializing the remaining entries to the identity. The assertion concerns unrestricted tuples.

\subsection*{1. A test on two entries}

Choose an involution \(s\) of \(G_2\). Its centralizer is \[
 H=(\mathrm{SL}_2\times\mathrm{SL}_2)/\langle(-I,-I)\rangle
   \simeq\mathrm{SO}_4,\qquad s=[I,-I],
\] as in \href{https://arxiv.org/abs/1806.06316v6}{Yu, proof of Proposition 2.1}. Equivalently use the quaternion subalgebra model below. For a pair \(a,b\in H\) write their lifts as \((X_1,Y_1),(X_2,Y_2)\) and set \[
 (x_1,x_2,x_3)=(\operatorname{tr} X_1,\operatorname{tr} X_2,\operatorname{tr} X_1 X_2),
\] with the same notation \(y\) for the other factor. Then \[
                       h(a,b)=x_1 x_2 y_3
\] is regular and \(H\)-invariant. Both independent changes of lifts preserve it.

Set \(U=\operatorname{diag}(\xi,\xi^{-1})\) with \(\xi\) a primitive cube root, and fix \[
            a=[U,-U],\qquad a^3=s.
\] The entries \(X_2,Y_2\) are arbitrary. Use independent coordinates \[
        u=(x_2,x_3),\qquad v=(y_2,-y_3).
\] Indeed \(\operatorname{tr} B,\operatorname{tr}(UB)\) are independent linear combinations of the two diagonal entries of \(B\), which can be arbitrary in \(\mathrm{SL}_2\) by choosing the upper right entry \(1\) and adjusting the lower left.

Every element of \(W_2(H)\) on this slice has \textbf{symmetric} matrix of coefficients of \(u_i v_j\) at the origin. To see this, the class functions on \(H\) are generated by the two squared traces and the product of the two unsquared traces by Yu Lemma 4.2. For any word \(w\), the two traces are \[
                P_w(u),\qquad (-1)^{\#_1(w)}P_w(v)
\] with the same polynomial by the two-matrix trace identity (Yu Lemma 4.1). Indeed the first trace triple is \((-1,u_1,u_2)\). In the second factor replace \(-U\) by \(U\), extracting the indicated sign from the word. The resulting triple is \((-1,v_1,v_2)\). Replacing the second entry by its negative shows \(P_w(-u)=(-1)^{\#_2(w)}P_w(u)\). In particular none of the three class-function generators evaluated on a word has a linear term. A square on one side has no mixed terms. The product has mixed matrix \(\pm l l^t\) for the linear coefficient vector \(l\) of \(P_w\). Since the linear terms vanish, products preserve symmetry of the mixed matrix, even with nonzero constants. Here \(x_1=-1\) and \(y_3=-v_2\), so \(h=u_1v_2\) on this slice. Its mixed matrix is not symmetric.

\subsection*{2. Keeping the involution without spending a third variable}

There is a regular invariant \(F\) on \(G_2^2\) restricting to \(h\) on the slice above. Here are two proofs.

\textbf{Closed orbit.} Let \(\mathcal O\) be the conjugacy class of \(s\). It is closed since \(s\) is semisimple. In \(G_2^3\) take the closed subvariety \[
 Z=\{(t,a,b):t\in\mathcal O,\ [t,a]=[t,b]=1\}.
\] Over \(t=s\) the fibre is \(H^2\). Transport \(h\) by conjugation to each fibre. This is well-defined and regular because the pullback to \(G_2\to\mathcal O=G_2/H\) is the product with \(H^2\), and \(h\) is \(H\)-invariant. Equivalently use local étale sections of this smooth quotient. Exactness of invariants in characteristic zero extends it to a regular invariant \(\widetilde h\) on \(G_2^3\). Now set \(F(a,b)=\widetilde h(a^3,a,b)\). On the slice the first entry equals \(s\) exactly. The restriction of every \(G_2\) word invariant is an \(H\) word invariant. Section 1 therefore rules out \(F\in W_2(G_2)\).

\textbf{An explicit formula.} Use the trace-zero octonions \(V\), the symmetric bilinear form obtained by polarizing the norm with the factor \(1/2\), and the equivariant cross product \(J_z(w)=z\times w\) (half the commutator). For an orthonormal basis \((z_i)_{i=1}^7\) and the matrices \(A,B\) of \(a,b\) on \(V\) put \[
 P=(1+A^3)/2,\quad Q=(1-A^3)/2,\quad L_i=Q J_{Pz_i} Q,
\] \[
 F_0(a,b)=\tfrac12\left(\operatorname{tr}(QAB)-
                      \sum_{i=1}^7\operatorname{tr}(A L_i B L_i)\right).
\] This is regular everywhere. The contraction is independent of the orthonormal basis and the cross product is equivariant, so it is invariant. No assertion that \(P,Q\) are projectors outside the slice is needed.

For clarity use complexified quaternions \(\mathbb H_{\mathbf C}=M_2(\mathbf C)\) with conjugation the adjugate. In the octonion law \[
 (z,w)(z',w')=(zz'-\overline{w'}w,\ w'z+w\overline{z'}),
\] the pair \((X,Y)\) acts by \((XzX^{-1},YwX^{-1})\), as direct substitution shows. Its kernel is the diagonal sign. On the slice \(P,Q\) project to the imaginary quaternions and the second quaternion copy respectively. For a unit imaginary quaternion \(z\) in the first summand, \(L_z\) acts on the second by \(w\mapsto wz\). Use \(i,j,k\) for an orthonormal basis of the imaginary first summand. The identity \[
             \sum_{z=i,j,k} z T z=T-2\operatorname{tr}(T)I
\] follows on \(1,i,j,k\). Since \(w\mapsto RwS\) has trace \(\operatorname{tr}(R)\operatorname{tr}(S)\), the sum in \(F_0\) equals \[
 y_3\sum_z\operatorname{tr}(z X_2^{-1} z X_1^{-1})
              =y_3(x_3-2x_2 x_1).
\] The first trace is \(x_3y_3\), giving \(F_0=h\). This also proves the counterexample directly. For \(n>2\) use the first two entries only and specialize the remaining entries to the identity in any proposed word expression.

\textbf{A four-dimensional coefficient ring.} Over \(A_0=\mathbf C[e,d]/(e^2,d^2)\) take the two pairs of slice coordinates \[
           (u,v)=((e,0),(0,d)),\qquad ((0,e),(d,0)).
\] They lift to matrices over \(A_0\) by the determinant-one construction in §1, with the same reduction at the origin. Only the constant and the mixed coefficients survive. Every word class function therefore takes identical values on these pairs, while \(F_0\) gives \(ed\) and \(0\). Evaluating all tuple invariants on the resulting two representations of the free group gives distinct pseudocharacters over \(A_0\) with identical one-argument data. This concerns a nonreduced ring and is compatible with separation on complex points.

\subsection*{3. The character morphism}

\textbf{Lawton--Sikora.} \href{https://arxiv.org/pdf/1604.02164v3\#page=8}{Question 11, p. 8} asks if the character morphism, after dividing by trace-preserving outer automorphisms, is an isomorphism for all quasi-simple groups in minimal dimension and free groups. For \(G_2\) the outer automorphism group is trivial. Its minimal nontrivial representation is the faithful representation of dimension seven used above. Indeed the dimensions of the two fundamental representations are seven and fourteen and the Weyl dimension factors are monotone in the dominant weight coordinates. Thus its trace ring is contained in \(W_n\) and \(F_0\) disproves surjectivity on rings for \textbf{every free rank at least two}. This answers the universal question negatively. In fact the trace ring is \(W_n\) here. The other fundamental representation is the kernel of the cross product on \(\bigwedge^2 V\), so its character at \(g\) is \[
     \frac{(\operatorname{tr}_V g)^2-\operatorname{tr}_V(g^2)}{2}
                                      -\operatorname{tr}_V g.
\] The two fundamental characters generate the class functions by highest-weight triangularity. Thus \href{https://arxiv.org/pdf/1604.02164v3\#page=7}{their Theorem 10(3)} describes a strict normalization in this example.

\end{document}